\documentclass[11pt,a4paper,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{20,67,103}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={Generic lack of higher integrability for Leray-Hopf solutions on R3},
  pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\X}{L^2_\sigma}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\Om}{\Omega}
\newcommand{\eps}{\varepsilon}
\newcommand{\ur}{U^\rho}
\newcommand{\uz}{U^z}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\curl}{curl}
\newcommand{\mixed}[3]{L^{#1}(0,#3;L^{#2})}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\title[Lack of higher integrability]
{Generic lack of higher integrability for\\
 Leray--Hopf solutions of the Navier-Stokes equations on \(\R^3\)}
\date{December 15, 2026}
\author{Contributor: Sauli Lindberg}

\begin{document}
\begin{abstract}
We report a proposed AI generated proof of the following claim. For a dense \(G_\delta\) set of divergence-free initial data in \(L^2(\R^3)\),
every Leray--Hopf solution of the unforced Navier--Stokes equations
fails to belong to \(L^r(0,T;L^s)\) whenever \(2/r+3/s<3/2\). The same set works for every positive viscosity and every \(T>0\). This is a preliminary version of the paper; we intend to write a polished one in the near future.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:scope}

We consider the unforced Navier-Stokes system
\begin{equation}\label{eq:NS}
 \partial_t u+(u\cdot\nabla)u-\nu\Delta u+\nabla p=0,
 \qquad \Div u=0,\qquad u(0)=u_0,
\end{equation}
where $\nu > 0$. In this paper, the initial data \(u_0 \in \X=\X(\R^3)=\{f\in L^2(\R^3;\R^3):\Div f=0\}\), where the
divergence is taken in the sense of distributions. All spatial norms are on \(\R^3\) unless a domain is indicated.
The brackets \(\ip fg\) denote integration of the componentwise
product over space, including \(L^1\)--\(L^\infty\) pairings. We use the notations
\((u\otimes v)_{ij}=u_i v_j\), \((\nabla b)_{ij}=\partial_j b_i\)
and \((\Div A)_i=\sum_j\partial_j A_{ij}\).

A \emph{Leray--Hopf solution} on \([0,T]\) is a field
\(u\in C_w([0,T];\X)\cap L^2(0,T;\dot H^1)\) with \(u(0)=u_0\)
such that for every divergence-free
\(\varphi\in C_c^\infty([0,T)\times\R^3;\R^3)\),
\begin{equation}\label{eq:weak}
 \int_0^T\!\left[\ip{u}{\partial_t\varphi}
    +\ip{u\otimes u}{\nabla\varphi}
    -\nu\ip{\nabla u}{\nabla\varphi}\right]\dd t
       =-\ip{u_0}{\varphi(0)},
\end{equation}
and
\begin{equation}\label{eq:energy}
 \frac12\norm{u(t)}_2^2+\nu\int_0^t\norm{\nabla u(\tau)}_2^2\dd\tau
 \leq \frac12\norm{u_0}_2^2 .
\end{equation}
Here \(u \in C_w([0,T];\X)\) means that for each $v \in \X$, the mapping $t \mapsto \langle u(t),v \rangle \colon [0,T] \to \R$ is continuous. For every $u_0 \in \X$, a Leray-Hopf solution exists on $[0,\infty)$, as proved by Leray~\cite{Ler}. See e.g.~\cite{RRS} for standard theory of Leray-Hopf solutions. By the homogeneous Sobolev inequality $\dot{H}^1 \hookrightarrow L^6$ and interpolation, Leray-Hopf solutions belong to $L^r(0,T;L^s)$ whenever $\tfrac{2}{r} + \tfrac{3}{s} = \tfrac{3}{2}$ and $2 \leq s \leq 6$.

To the author's knowledge, it has remained open whether Leray-Hopf solutions generally enjoy \emph{any} higher integrability in the $L^r(0,T;L^s)$ scale, that is, whether there exist $r,s \in [1,\infty]$ with $\tfrac{2}{r}+\tfrac{3}{s} < \tfrac{3}{2}$ such that every Leray-Hopf solution belongs to $L^r(0,T;L^s)$. In the main theorem of this paper, we give a negative answer:

\begin{theorem}\label{thm:main}
There is a dense \(G_\delta\) set \(\mathcal G\subset \X\) such that,
for every \(u_0\in\mathcal G\), every \(\nu>0\), every \(T>0\) and every
Leray--Hopf solution of \eqref{eq:NS} on \([0,T]\),
\begin{equation}\label{eq:claim}
 u\notin\mixed{r}{s}{T}
 \qquad\text{for all }1\leq r,s\leq\infty
 \text{ with }\quad \frac2r+\frac3s<\frac32 .
\end{equation}
\end{theorem}

Theorem \ref{thm:main} goes beyond~\cite[Theorem 1.2 and Corollary 4.3]{L} which prove an analogous result in the range $\tfrac{5}{2r} + \tfrac{3}{s} < \tfrac{3}{2}$. In the rest of the sections we give an AI generated proposed proof of Theorem \ref{thm:main}. This is a preliminary version of the paper that lacks context, coherence and intuition (among other things). The author intends to write a polished version in the near future.



\section{A persistent axisymmetric flow}\label{sec:ring}
We will use an auxiliary smooth axisymmetric solution without swirl which is specified in Lemma \ref{lem:ring} below. We use cylindrical coordinates. 
Write \(x=(x_1,x_2,z)\), \(\rho=(x_1^2+x_2^2)^{1/2}\), and for \(\rho>0\)
put
\[
 e_\rho=(x_1,x_2,0)/\rho,\qquad
 e_\theta=(-x_2,x_1,0)/\rho,\qquad e_z=(0,0,1).
\]
Our meridian domain is \(\Om=(0,\infty)\times\R\), with measure
\(\dd A=\dd\rho\,\dd z\). For any axisymmetric scalar \(f\),
\begin{equation}\label{eq:volume}
 \int_{\R^3}f(x)\dd x=2\pi\int_\Om f(\rho,z)\,\rho\dd A
\end{equation}
whenever the integrals are defined.

Choose \(0\leq\zeta_0\in C_c^\infty(\Om)\) not identically zero.
Set
\begin{equation}\label{eq:datum}
 \omega_0(x)=\zeta_0(\rho,z)e_\theta,\qquad
 U_0=\curl(-\Delta)^{-1}\omega_0,\qquad
 \eta_0=\zeta_0/\rho .
\end{equation}
Extend the vorticity and the quotient by zero on the $z$-axis. Define
\begin{equation}\label{eq:constants}
 K=\norm{\eta_0}_\infty,\quad
 M_0=\int_\Om\zeta_0\dd A,\quad
 I_0=\int_\Om\rho^2\zeta_0\dd A,\quad
 E=\norm{U_0}_2^2,\quad D=2\pi K I_0 .
\end{equation}
All five numbers are finite and strictly positive, as verified below.

\begin{lemma}[Persistence on the viscous time scale]\label{lem:ring}
For each \(\mu>0\) there is a global smooth axisymmetric solution
without swirl \(U^\mu\) of \eqref{eq:NS} with viscosity \(\mu\) and
datum \eqref{eq:datum}. Put \(c=E/(4D)\). For every \(2<s\leq\infty\)
there is \(b_s>0\), depending only on \(s\) and the chosen datum,
such that
\begin{equation}\label{eq:persist}
 \norm{U^\mu(t)}_s\geq b_s
 \qquad\text{whenever}\qquad \mu>0,\quad 0\leq t\leq c/\mu .
\end{equation}
\end{lemma}

\begin{proof}
We prove the estimates first on an arbitrary compact subinterval
of the smooth lifespan. This order lets us justify the integrations
without assuming uniform-in-\(\mu\) bounds on higher derivatives.
The classical no-swirl theory is due to
\cite{Lady,UY}; see also \cite{LMNP}. The two moment identities below
are the smooth-data versions of \cite[Lemmas~5.1 and~6.4]{GS}.
We give their proofs, including the boundary terms.

\step{1. The initial velocity and its symmetries.}
The support of \(\zeta_0\) stays a positive distance from \(\rho=0\).
Thus the unit vector in \eqref{eq:datum} creates no singularity:
\(\omega_0\in C_c^\infty(\R^3;\R^3)\).
Writing \(\omega_0=(-x_2,x_1,0)\eta_0\), its divergence for \(\rho>0\)
is
\[
 -x_2\frac{x_1}{\rho}\partial_\rho\eta_0+
 x_1\frac{x_2}{\rho}\partial_\rho\eta_0=0.
\]
It also vanishes near the $z$-axis. Use the Fourier convention for which
\(\widehat{\partial_j f}=i\xi_j\widehat f\). For \(\xi\ne0\),
\[
 \widehat U_0(\xi)=\frac{i\xi\times\widehat\omega_0(\xi)}{|\xi|^2},
 \qquad
 i\xi\times\widehat U_0
 =\widehat\omega_0-\frac{\xi(\xi\cdot\widehat\omega_0)}{|\xi|^2}
 =\widehat\omega_0 .
\]
Also \(\xi\cdot\widehat U_0=0\). At the origin the possible singularity
of \(\widehat U_0\) is bounded by \(C|\xi|^{-1}\), whose square has
integral \(4\pi C^2\int_0^1\dd r\) on the unit ball. At infinity
\(\widehat\omega_0\) decreases faster than any power. Consequently
\(U_0\in \X\cap H^m\) for every nonnegative integer \(m\), and
\(\curl U_0=\omega_0\) distributionally. Hence \(E>0\).
The assertions about \(K,M_0,I_0,D\) follow from the support and
sign of \(\zeta_0\).

For an orthogonal matrix \(Q\) fixing \(e_z\), the explicit expression
for \(\omega_0\) gives
\(\omega_0(Qx)=(\det Q)Q\omega_0(x)\); the sign changes under
reflection. Since
\((Qa)\times(Qb)=(\det Q)Q(a\times b)\), the two signs cancel
in the Fourier formula for the velocity. Thus \(U_0(Qx)=Q U_0(x)\).
Rotations give axisymmetry, and reflection in the plane through the
$z$-axis and \(x\) reverses \(e_\theta\) while fixing \(x\). The velocity
has zero azimuthal component.

Fix \(\mu>0\). By the local construction in Appendix~\ref{sec:local}
let \(U=U^\mu\) be the smooth solution on its maximal interval
\([0,T_*)\). For every such \(Q\), \(Q^tU(t,Qx)\) solves the same
equation with the same datum. Uniqueness in the smooth class therefore
preserves the symmetries. We write
\begin{align*}
 U&=\ur e_\rho+\uz e_z, & \partial_\rho\ur+\ur/\rho+\partial_z\uz&=0,\\
 \omega&=\curl U=\zeta e_\theta, & \zeta&=\partial_z\ur-\partial_\rho\uz .
\end{align*}
Here and below superscripts \(\rho,z\) indicate components of \(U\);
the viscosity superscript is suppressed.

\step{2. Regularity on the $z$-axis.}
Fix \(0<S<T_*\). All spatial derivatives of \(U\) are bounded on
\([0,S]\) by Sobolev embedding. On the signed line \((a,0,z)\),
rotation by \(\pi\) shows that \(U_1\) and \(\omega_2\) are odd in
\(a\), whereas \(U_3\) is even. For \(a>0\) these are precisely
\(\ur,\zeta,\uz\). For an odd smooth function \(h\) the identity
\[
 h(a)/a=\int_0^1h'(\sigma a)\dd\sigma
\]
gives a smooth even extension of the quotient through zero. In
particular, \(\ur/\rho\) and \(\eta=\zeta/\rho\) extend evenly and
smoothly, \(\zeta(t,0,z)=0\), and
\begin{equation}\label{eq:axis}
 \partial_\rho\zeta(t,0,z)=\eta(t,0,z),\qquad
 \partial_\rho\eta(t,0,z)=0 .
\end{equation}
The quotient formula gives boundedness near the $z$-axis uniformly
on this time interval; away from it division is harmless.
A smooth even function of a signed radius defines a smooth radial
function in any number of transverse dimensions: Taylor expansion
to arbitrarily high even order gives a polynomial in the squared
radius and a remainder whose derivatives up to any prescribed
lower order vanish at zero. This also applies with \(t,z\) as
parameters. For general $z$-axis regularity conditions see \cite{LW}.

\step{3. Vorticity equation and the five-dimensional lift.}
Taking the curl of \eqref{eq:NS} gives
\[
 \partial_t\omega+(U\cdot\nabla)\omega
    =(\omega\cdot\nabla)U+\mu\Delta\omega .
\]
Since
\(\partial_\theta e_\rho=e_\theta\) and
\(\partial_\theta^2 e_\theta=-e_\theta\),
the stretching term is \((\zeta/\rho)\ur e_\theta\) and the vector
Laplacian contributes the extra term \(-\zeta e_\theta/\rho^2\).
There is no angular derivative in \(U\cdot\nabla\). Thus
\begin{equation}\label{eq:zeta}
 \partial_t\zeta+\ur\partial_\rho\zeta+\uz\partial_z\zeta
 -\frac{\ur}{\rho}\zeta
 =\mu\left(\partial_{\rho\rho}\zeta+\frac1\rho\partial_\rho\zeta
          -\frac{\zeta}{\rho^2}+\partial_{zz}\zeta\right).
\end{equation}
Substitute \(\zeta=\rho\eta\). The term \(\ur\eta\) from radial
transport cancels stretching. On the right
\[
 (\partial_{\rho\rho}+\rho^{-1}\partial_\rho-\rho^{-2})(\rho\eta)
 =2\eta_\rho+\rho\eta_{\rho\rho}
     +\eta/\rho+\eta_\rho-\eta/\rho
 =\rho\eta_{\rho\rho}+3\eta_\rho .
\]
Dividing by \(\rho\) gives the equation in \cite[eq.~(1.8)]{GS},
with viscosity retained:
\begin{equation}\label{eq:eta}
 \partial_t\eta+\ur\partial_\rho\eta+\uz\partial_z\eta
   =\mu(\partial_{\rho\rho}+3\rho^{-1}\partial_\rho+\partial_{zz})\eta .
\end{equation}
For \(Y=(y,z)\in\R^4\times\R\), put \(r=|y|\) and define
\[
 H(t,Y)=\eta(t,r,z),\qquad
 B(t,Y)=\big((\ur(t,r,z)/r)y,\,\uz(t,r,z)\big).
\]
By Step 2 these extensions are smooth at \(r=0\). The drift is bounded
because \(|B|^2=|\ur|^2+|\uz|^2\), and \(H\) is bounded as well.
The radial part of \(\Delta_y\) is \(\partial_{rr}+3r^{-1}\partial_r\).
Equation \eqref{eq:eta} therefore reads
\[
 \mathcal L H:=\partial_t H+B\cdot\nabla_Y H-\mu\Delta_Y H=0
 \quad\text{on }[0,S]\times\R^5 ,
\]
including \(r=0\) by continuity. No boundary condition or divergence
condition on the lifted drift is required.

\step{4. Positivity, upper bound and decay for integrations by parts.}
Here is the whole-space comparison argument. If a bounded function
\(v\) satisfies \(\mathcal Lv\le0\) and \(v(0,\cdot)\le0\), subtract
\(\epsilon e^{At}(1+|Y|^2)\). With \(L=\sup|B|\), the image of
the barrier under \(\mathcal L\), divided by \(\epsilon e^{At}\), is
\[
 A(1+|Y|^2)+2B\cdot Y-10\mu
 \ge (A-L)(1+|Y|^2)-10\mu>0
\]
for \(A>L+10\mu\). The difference is negative for large \(|Y|\)
uniformly in time and at time zero. A positive maximum at positive
time would have nonnegative time derivative, zero spatial gradient
and nonpositive Laplacian, a contradiction. This includes a maximum
at \(S\) by taking a left derivative. Letting \(\epsilon\downarrow0\)
gives \(v\le0\). Applying this to \(-H\) and \(H-K\) proves
\begin{equation}\label{eq:positive}
 0\le\eta\le K,\qquad 0\le\zeta\le K\rho .
\end{equation}
The value of \(K\) is independent of \(S\) and \(\mu\).

We also need integrability at spatial infinity, not just boundedness.
Take \(\phi(Y)=(1+|Y|^2)^{-4}\). Direct differentiation gives
\[
 \frac{\nabla\phi}{\phi}=\frac{-8Y}{1+|Y|^2},\qquad
 \frac{\Delta\phi}{\phi}=\frac{-40}{1+|Y|^2}
               +\frac{80|Y|^2}{(1+|Y|^2)^2}.
\]
Both ratios are bounded. Choose \(A_1\) at least
\(L\norm{\nabla\phi/\phi}_\infty+\mu\norm{\Delta\phi/\phi}_\infty\).
Then
\(\mathcal L(e^{A_1t}\phi)\ge0\). Compact support of \(H(0)\)
gives \(H(0)\le C_0\phi\). Comparing \(H\) to \(C_0e^{A_1t}\phi\)
shows that
\begin{equation}\label{eq:decay}
 0\le\eta(t,\rho,z)\le C_{S,\mu}(1+\rho^2+z^2)^{-4},
 \qquad 0\le t\le S .
\end{equation}
This auxiliary constant need not be uniform in viscosity or time.
It implies, uniformly on this particular interval, integrability of
\((1+\rho^2)\zeta\) in \(\dd A\) and \(\eta(t,0,\cdot)\) in \(\dd z\).
For instance, in polar coordinates on the half-plane the largest
power to integrate at infinity is bounded by \(C r^4(1+r^2)^{-4}\dd r\).
No decay estimates on derivatives will be needed.

\step{5. The boundary term and the circulation.}
Because \(\partial_\rho\ur+\partial_z\uz=-\ur/\rho\),
equation \eqref{eq:zeta} has the conservative form
\begin{equation}\label{eq:cons}
 \partial_t\zeta+\partial_\rho(\ur\zeta)+\partial_z(\uz\zeta)
 =\mu\{\partial_\rho(\partial_\rho\zeta+\zeta/\rho)
                 +\partial_{zz}\zeta\}.
\end{equation}
Let \(\psi\) be smooth with compact support in the closed half-plane
and even across \(\rho=0\). Write \(V=(\ur,\uz)\),
\(\nabla_*=(\partial_\rho,\partial_z)\) and
\[
 \mathcal A\psi=\partial_{\rho\rho}\psi-\rho^{-1}\partial_\rho\psi
                         +\partial_{zz}\psi .
\]
Multiply \eqref{eq:cons} by \(\psi\) and integrate in \(\dd A\).
The radial transport flux vanishes at zero. For the radial diffusion,
at each \(z\) we have
\begin{align*}
 \int_0^\infty\!\psi\,\partial_\rho(\partial_\rho\zeta+\zeta/\rho)\dd\rho
 &= -2\psi(0,z)\eta(t,0,z)
       -\int_0^\infty\!\psi_\rho(\partial_\rho\zeta+\zeta/\rho)\dd\rho\\
 &= -2\psi(0,z)\eta(t,0,z)
       +\int_0^\infty\!(\psi_{\rho\rho}-\psi_\rho/\rho)\zeta\dd\rho .
\end{align*}
In the first line the two pieces of the flux each tend to
\(\eta(t,0,z)\) by \eqref{eq:axis}. In the second line the boundary
term involving \(\psi_\rho\zeta\) is zero. There is no \(z\)-boundary
term. Integrating also in time gives
\begin{align}
 \int_\Om\psi(\zeta(t)-\zeta_0)\dd A
 &=\int_0^t\!\!\int_\Om
      \zeta(V\cdot\nabla_*\psi+\mu\mathcal A\psi)\dd A\dd\tau
       \notag\\
 &\quad-2\mu\int_0^t\!\!\int_\R\psi(0,z)\eta(\tau,0,z)\dd z\dd\tau .
 \label{eq:momenttest}
\end{align}

Take \(\chi\in C_c^\infty(\R)\) with \(0\le\chi\le1\), equal to
one on \([0,1]\) and zero on \([4,\infty)\), and let
\(\chi_R=\chi((\rho^2+z^2)/R^2)\) for \(R\ge1\). On the annulus
\(A_R=\{R\le(\rho^2+z^2)^{1/2}\le2R\}\),
\[
 |\nabla_*\chi_R|\le C/R,\quad
 |\mathcal A\chi_R|\le C/R^2,\quad
 \rho^{-1}\partial_\rho\chi_R=2\chi'((\rho^2+z^2)/R^2)/R^2 .
\]
The derivatives vanish off this annulus. With \(\psi=\chi_R\), the
absolute value of the volume integral on the right of
\eqref{eq:momenttest} is bounded by
\(C(L/R+\mu/R^2)\int_0^t\int_\Om\zeta\dd A\dd\tau\), which tends to
zero by \eqref{eq:decay}. Dominated convergence applies to the two
time slices and the $z$-axis integral. Thus
\begin{equation}\label{eq:circ}
 \int_\Om\zeta(t)\dd A
 =M_0-2\mu\int_0^t\!\!\int_\R\eta(\tau,0,z)\dd z\dd\tau
 \le M_0 .
\end{equation}
In particular the circulation can decrease even though the equation
was written in divergence form.

\step{6. Conservation of the impulse.}
Now insert \(\psi=\rho^2\chi_R\) into \eqref{eq:momenttest}. This
time the $z$-axis term is zero. Since
\(\mathcal A(\rho^2)=2-2=0\), the product rules give
\begin{align*}
 \mathcal A(\rho^2\chi_R)&=\rho^2\mathcal A\chi_R+4\rho\partial_\rho\chi_R,\\
 V\cdot\nabla_*(\rho^2\chi_R)&=2\rho\ur\chi_R+\rho^2 V\cdot\nabla_*\chi_R .
\end{align*}
The first line is bounded by \(C\mathbf 1_{A_R}\). The final term
in the second line is bounded by \(C L\rho\,\mathbf 1_{A_R}\)
because \(\rho\le2R\) on the annulus. After multiplication by
\(\zeta\), both error terms tend to zero in space-time \(L^1\)
by \eqref{eq:decay}. The same estimate justifies passing to the
limit in the main terms. We have proved
\begin{equation}\label{eq:impulsepre}
 \int_\Om\rho^2\zeta(t)\dd A-I_0
 =2\int_0^t\!\!\int_\Om \rho\ur\zeta\dd A\dd\tau .
\end{equation}

To see the remaining cancellation, note that
\((U\times\omega)\cdot e_z=\ur\zeta\). At each time,
\begin{align*}
 2\pi\int_\Om\rho\ur\zeta\dd A
 &=\int_{\R^3}(U\times\omega)\cdot e_z\dd x\\
 &=\int_{\R^3}\left\{\partial_z\left(\frac{|U|^2}{2}\right)
                 -\Div(U^z U)\right\}\dd x=0 .
\end{align*}
The second equality uses the vector identity from Step 3 and
\(\Div U=0\). To justify the zero, test the identity with
\(\chi(|x|^2/R^2)\). Integration by parts bounds the right side by
\(C R^{-1}\norm U_2^2\), whereas the left side converges by
\(\norm{U\times\omega}_1\le\norm U_2\norm\omega_2<\infty\).
Substituting in \eqref{eq:impulsepre} proves
\begin{equation}\label{eq:impulse}
 \int_\Om\rho^2\zeta(t)\dd A=I_0,\qquad 0\le t\le S .
\end{equation}

\step{7. Uniform enstrophy, global continuation and the energy lower bound.}
For a divergence-free \(H^1\) field, Plancherel and
\(|\xi\times\widehat U|^2=|\xi|^2|\widehat U|^2-
|\xi\cdot\widehat U|^2\) give
\(\norm{\nabla U}_2=\norm{\curl U}_2\). Hence
\begin{align}
 \norm{\nabla U(t)}_2^2
 &= 2\pi\int_\Om\rho\zeta(t)^2\dd A
  = 2\pi\int_\Om \eta(t)\rho^2\zeta(t)\dd A
 \le 2\pi K I_0=D .\label{eq:enstrophy}
\end{align}
The second equality uses \(\zeta=\rho\eta\), and the last step uses
both signs in \eqref{eq:positive} and \eqref{eq:impulse}.
Only the fixed initial data occur in \(D\).

For the smooth solution we may take the \(L^2\) inner product of
the projected equation with \(U\). The orthogonal projection leaves
this test field fixed, the Laplacian gives \(-\norm{\nabla U}_2^2\)
and the convection integral is \(\int\Div(U|U|^2/2)=0\).
Indeed \(U|U|^2\in L^1\) by \(U\in L^\infty\cap L^2\), so the cutoff
argument above applies. Integrating gives
\begin{equation}\label{eq:smoothEE}
 \norm{U(t)}_2^2+2\mu\int_0^t\norm{\nabla U(\tau)}_2^2\dd\tau=E .
\end{equation}
This equality is used only for the smooth flow. The bound
\(\norm{U(t)}_{H^1}^2\le E+D\) holds throughout \([0,T_*)\),
since \(S<T_*\) was arbitrary. The continuation argument in
Appendix~\ref{sec:local} now implies \(T_*=\infty\) for each fixed
\(\mu>0\). Combining \eqref{eq:enstrophy} and \eqref{eq:smoothEE},
\begin{equation}\label{eq:Elower}
 \norm{U(t)}_2^2\ge E-2\mu Dt\ge E/2
 \quad\text{for}\quad 0\le t\le \frac{E}{4D\mu}.
\end{equation}

\step{8. A uniform bound below the energy exponent.}
On \(\R^3\), \eqref{eq:Elower} alone does not bound \(\norm U_s\)
from below when \(s>2\): the fields \(R^{-3/2}f(x/R)\) have fixed
\(L^2\) norm and \(L^s\) norm tending to zero as \(R\to\infty\).
We prevent this spreading by an upper bound in \(L^{9/5}\).

By \eqref{eq:volume}, nonnegativity and Cauchy--Schwarz for the
measure \(\zeta(t)\dd A\),
\begin{equation}\label{eq:curlone}
 \norm{\omega(t)}_1=2\pi\int_\Om\rho\zeta(t)\dd A
 \le 2\pi\left(\int_\Om\zeta(t)\dd A\right)^{1/2}
          \left(\int_\Om\rho^2\zeta(t)\dd A\right)^{1/2}
 \le 2\pi(M_0I_0)^{1/2}=:A_0 .
\end{equation}
This time both \eqref{eq:circ} and \eqref{eq:impulse} were needed.
As \(8/9=(7/9)\cdot1+(2/9)\cdot(1/2)\), interpolation yields
\[
 \norm{\omega(t)}_{9/8}
 \le\norm{\omega(t)}_1^{7/9}\norm{\omega(t)}_2^{2/9}
 \le A_0^{7/9}D^{1/9}.
\]
At each time \(U=\curl(-\Delta)^{-1}\omega\). To spell out the
inversion, the differentiated Newton kernel gives the candidate
\[
 V_\omega(x)=\frac{1}{4\pi}\int_{\R^3}
              \frac{\omega(y)\times(x-y)}{|x-y|^3}\dd y,\qquad
 |V_\omega(x)|\le \frac{1}{4\pi}
          \int_{\R^3}\frac{|\omega(y)|}{|x-y|^2}\dd y .
\]
The Hardy--Littlewood--Sobolev inequality of order one \cite{Lieb}
maps the last potential from \(L^p\) to \(L^q\) for \(1<p<3\) and
\(1/q=1/p-1/3\). First use \(p=6/5\), available by interpolation
between \(1\) and \(2\), to see \(V_\omega\in L^2\).
Approximating \(\omega\) in \(L^{6/5}\) by smooth compactly supported
functions proves \(-\Delta V_\omega=\curl\omega\) in distributions:
the potentials converge in \(L^2\) and the curls converge on tests.
But \(\curl\omega=\nabla\Div U-\Delta U=-\Delta U\).
An \(L^2\) harmonic difference is zero, since its Fourier transform
is supported at a single point. This proves the claimed inversion
without a condition at spatial infinity. Next take \(p=9/8\);
then \(1/q=8/9-1/3=5/9\). It follows that
\begin{equation}\label{eq:low}
 \norm{U(t)}_{9/5}\le C_{\rm HLS}A_0^{7/9}D^{1/9}=:C_* .
\end{equation}
The normalization of the kernel is included in \(C_{\rm HLS}\).

\step{9. Interpolation and the constants.}
For \(2<s\le\infty\), put
\[
 \alpha_s=\frac{5/9-1/2}{5/9-1/s}=\frac{1}{10-18/s}.
\]
It satisfies \(0<\alpha_s<1\) and
\(1/2=(1-\alpha_s)5/9+\alpha_s/s\). H\"older's inequality, applied
to \(|U|^{2(1-\alpha_s)}|U|^{2\alpha_s}\), yields
\[
 (E/2)^{1/2}\le\norm{U(t)}_2
 \le\norm{U(t)}_{9/5}^{1-\alpha_s}\norm{U(t)}_s^{\alpha_s}
 \le C_*^{1-\alpha_s}\norm{U(t)}_s^{\alpha_s}
\]
on the interval in \eqref{eq:Elower}. At \(s=\infty\) the same
estimate is \(\int |U|^2\le\norm U_\infty^{1/5}\int |U|^{9/5}\).
Thus one may take
\begin{equation}\label{eq:constb}
 c=\frac{E}{4D},\qquad
 b_s=\left(\frac{(E/2)^{1/2}}{C_*^{1-\alpha_s}}\right)^{1/\alpha_s}>0 .
\end{equation}
No positive-time derivative norm of the smooth solution and no constant from
\eqref{eq:decay} enters either expression. This proves the lemma.
\end{proof}

\begin{remark}[Related axisymmetric estimates]
The positive smooth ring in \eqref{eq:datum} is distinct from a
vortex filament, where the initial vorticity is a measure on a circle;
see \cite{GSfil} for that setting. For the use of impulse and
relative vorticity in energy conservation in the vanishing-viscosity
problem see \cite{NS}. Here we need a bound at positive viscosity for
a time interval growing like \(\mu^{-1}\), not convergence on a fixed
interval as \(\mu\downarrow0\).
\end{remark}

\section{Concentration at fixed energy}\label{sec:scale}

Fix \(\delta>0\), \(\lambda\ge1\) and a compact interval
\(J=[\nu_-,\nu_+]\subset(0,\infty)\), possibly a singleton.
The common initial perturbation is
\[
 w_0^\lambda(x)=\delta\lambda^{3/2}U_0(\lambda x),\qquad
 \norm{w_0^\lambda}_2^2
   =\delta^2\lambda^3\int_{\R^3}|U_0(\lambda x)|^2\dd x=\delta^2 E.
\]
We require a large mixed norm at every viscosity in \(J\).
Take the trial field \(w(t,x)=A U^\mu(Bt,\lambda x)\). The
coefficients of the time derivative, convection and negative
Laplacian are \(AB,A^2\lambda,\nu A\lambda^2\), respectively.
The pressure \(A^2 p^\mu(Bt,\lambda x)\) has gradient coefficient
\(A^2\lambda\). Factoring out \(AB\) recovers the original equation
exactly when \(B=A\lambda\) and \(\mu B=\nu\lambda^2\). Thus the
required solution is
\begin{equation}\label{eq:scale}
 w^{\lambda,\nu}(t,x)=\delta\lambda^{3/2}
 U^\mu(\delta\lambda^{5/2}t,\lambda x),\qquad
 \mu=\frac{\nu}{\delta\lambda^{1/2}} .
\end{equation}
The divergence is zero and \(w^{\lambda,\nu}(0)=w_0^\lambda\).
The interval guaranteed by Lemma~\ref{lem:ring} is determined by
\[
 Bt\le c/\mu\quad\Longleftrightarrow\quad
 \nu\lambda^2 t\le c.
\]
In particular, \(0\le t\le t_\lambda:=c/(\nu_+\lambda^2)\)
works for every \(\nu\in J\). The amplitude \(\delta\) cancels
from this time bound. Changing spatial variables and then using
\eqref{eq:persist}, we find
\[
 \norm{w^{\lambda,\nu}(t)}_s
  =\delta\lambda^{3/2-3/s}\norm{U^\mu(Bt)}_s
  \ge b_s\delta\lambda^{3/2-3/s}
 \qquad(0\le t\le t_\lambda).
\]
When \(s=\infty\), dilation preserves the essential supremum.
For finite \(r\), raise to the power \(r\), integrate in \(t\)
and take the \(r\)-th root; for \(r=\infty\), take the essential
supremum. This yields
\begin{equation}\label{eq:large}
 \inf_{\nu\in J}\norm{w^{\lambda,\nu}}_{\mixed{r}{s}{t_\lambda}}
 \ge b_s\delta(c/\nu_+)^{1/r}
       \lambda^{\,3/2-2/r-3/s}.
\end{equation}
The right side tends to infinity as $\lambda \to \infty$ for every fixed \(\delta>0\) in the strict range \eqref{eq:claim}. This by itself gives large
finite norms for different smooth data. To obtain infinite norms for
every solution from generic data, we need a comparison estimate.

\section{Relative energy with a smooth comparison field}\label{sec:comparison}

Write \(\PP\) for the orthogonal projection of \(L^2\) onto \(\X\).
Its matrix symbol is \({\rm Id}-\xi\otimes\xi/|\xi|^2\) for \(\xi\ne0\).
It is self-adjoint and contractive on \(L^2\) and commutes with
translations, derivatives and scalar Fourier multipliers. We use a
form of the weak--strong uniqueness calculation that allows a forcing
error on the smooth side; see e.g.~\cite{W,RRS} for background.

\begin{lemma}[Relative energy]\label{lem:comparison}
Let \(u\) be a Leray--Hopf solution at viscosity \(\nu>0\) on \([0,S]\).
Let \(b\in C([0,S];H^4\cap \X)\cap C^1([0,S];H^2)\), and put
\[
 F=\partial_t b-\nu\Delta b+\PP((b\cdot\nabla)b).
\]
Then
\begin{equation}\label{eq:stability}
 \sup_{0\le t\le S}\norm{u(t)-b(t)}_2
 \le \exp\left(\int_0^S\norm{\nabla b(t)}_\infty\dd t\right)
 \left(\norm{u_0-b(0)}_2+\int_0^S\norm{F(t)}_2\dd t\right).
\end{equation}
\end{lemma}

\begin{proof}
We justify the test, derive the relative energy inequality and
then pass from squared norms to norms. In particular no time
differentiation of \(\norm{u(t)}_2^2\) is used.

\step{1. Solenoidal tests with noncompact spatial support.}
For fixed \(f\in H^4\cap \X\), test \eqref{eq:weak} first with products
of a scalar time test and these approximants to \(f\).
The estimate
\(\big|\ip{u\otimes u}{\nabla f}\big|
 \le\norm u_2^2\norm{\nabla f}_\infty\)
and \(H^4\hookrightarrow W^{1,\infty}\) control the nonlinear term;
Cauchy--Schwarz controls the viscous term. Thus
\(\ip{u(t)}f\) has distributional derivative
\[
 L_t(f)=\ip{u\otimes u}{\nabla f}-\nu\ip{\nabla u}{\nabla f},
 \qquad
 |L_t(f)|\le C(\norm u_2^2+\nu\norm{\nabla u}_2)\norm f_{H^4}.
\]
The coefficient is integrable in time. The scalar function is
continuous, hence equals its absolutely continuous representative.
It follows for every \(0\le a\le d\le S\) that
\(\ip{u(d)-u(a)}f=\int_a^d L_\tau(f)\dd\tau\).

\step{2. Time-dependent tests.}
For a partition \(0=t_0<\cdots<t_k=t\), we write
\(\ip{u(t)}{b(t)}-\ip{u_0}{b(0)} = \sum_{j=0}^{k-1} \ip{u(t_{j+1})-u(t_j)}{b(t_j)}
 +\ip{u(t_{j+1})}{b(t_{j+1})-b(t_j)}\). On each subinterval use
\[
 \ip{u(t_{j+1})-u(t_j)}{b(t_j)}
 +\ip{u(t_{j+1})}{b(t_{j+1})-b(t_j)}
 =\int_{t_j}^{t_{j+1}}\!
   \left[L_\tau(b(t_j))+\ip{u(t_{j+1})}{\partial_\tau b(\tau)}\right]\dd\tau .
\]
As the mesh tends to zero, the first terms converge by the bound
on \(L_\tau\) and uniform \(H^4\) continuity of \(b\).
For each fixed \(\tau\), weak continuity of \(u\) gives convergence
of its pairing with \(\partial_\tau b(\tau)\), and a majorant is
\(\norm{u_0}_2\norm{\partial_\tau b(\tau)}_2\). Consequently
\begin{equation}\label{eq:cross}
 \ip{u(t)}{b(t)}-\ip{u_0}{b(0)}
 =\int_0^t\!\left[\ip u{\partial_\tau b}
       +\ip{u\otimes u}{\nabla b}-\nu\ip{\nabla u}{\nabla b}\right]\dd\tau .
\end{equation}

\step{3. Algebra and cancellation.}
Set \(z=u-b\). Substituting
\(\partial_t b=F+\nu\Delta b-\PP((b\cdot\nabla)b)\)
in \eqref{eq:cross} is legitimate because \(F\in C_t L^2_x\).
Since \(\PP u=u\) and \(\ip u{\Delta b}=-\ip{\nabla u}{\nabla b}\)
for almost every time, the integrand becomes
\[
 \ip uF-2\nu\ip{\nabla u}{\nabla b}
 +\ip{(z\cdot\nabla)b}u .
\]
On the other hand, taking the inner product of the equation for
\(b\) with \(b\) gives
\[
 \tfrac12\norm{b(t)}_2^2+\nu\int_0^t\norm{\nabla b}_2^2\dd\tau
 =\tfrac12\norm{b(0)}_2^2+\int_0^t\ip Fb\dd\tau .
\]
Both \(\ip{(b\cdot\nabla)b}b\) and
\(\ip{(z\cdot\nabla)b}b\) vanish: they pair a solenoidal \(L^2\)
field with \(\nabla(|b|^2/2)\), and \(|b|^2/2\in H^1\) can be
approximated there by compactly supported smooth scalars.
Add the last energy identity to \eqref{eq:energy} and subtract
\eqref{eq:cross} with its substituted integrand. The two gradient
squares and the cross term complete a square. Since \(u=b+z\),
\begin{equation}\label{eq:relative}
 \tfrac12\norm{z(t)}_2^2+\nu\int_0^t\norm{\nabla z}_2^2\dd\tau
 \le \tfrac12\norm{z(0)}_2^2
 -\int_0^t\big[\ip{(z\cdot\nabla)b}z+\ip Fz\big]\dd\tau .
\end{equation}

\step{4. The integral inequality for the norm.}
Set \(h=\norm z_2\), \(g=\norm{\nabla b}_\infty\), \(f=\norm F_2\).
Drop the nonnegative dissipation from \eqref{eq:relative} and
use \(|\ip{(z\cdot\nabla)b}z|\le gh^2\), \(|\ip Fz|\le fh\).
For \(\epsilon>0\) the positive absolutely continuous function
\[
 H_\epsilon(t)=\left(\epsilon^2+h(0)^2+
              2\int_0^t(gh^2+fh)\dd\tau\right)^{1/2}
\]
dominates \(h(t)\) at every time. Almost everywhere,
\[
 H_\epsilon'=(gh^2+fh)/H_\epsilon\le gH_\epsilon+f.
\]
Multiplying by \(\exp(-\int_0^t g)\) and integrating, we obtain
\(h(t)\le\exp(\int_0^t g)\big((\epsilon^2+h(0)^2)^{1/2}+\int_0^t f\big)\).
Let \(\epsilon\downarrow0\) and bound each integral by its value at
\(S\). This proves \eqref{eq:stability}. In particular, if \(F=0\)
and \(u_0=b(0)\), all solutions under consideration coincide with
\(b\) throughout its smooth lifespan.
\end{proof}

\section{Transfer to arbitrary open balls of data}\label{sec:transfer}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first prove nowhere density for a fixed finite pair, an upper
bound on the norm, a fixed time, and an entire compact viscosity
interval. We then pass to a countable family. For the use of
translations and Baire category in estimates for nonlinear equations
see \cite{GKL,L}; related separation of profiles for Navier--Stokes
is studied in \cite{Gal,Tao}. We only need a direct estimate on two
smooth fields.

\step{1. The sets to be excluded.}
Fix \(1<r<\infty\), \(2<s<\infty\) with \(2/r+3/s<3/2\), and
fix \(T,M>0\) and \(J=[\nu_-,\nu_+]\subset(0,\infty)\). Define
\(\mathcal F=\mathcal F(r,s,T,M,J)\) to be the set of all \(u_0\in \X\)
for which there exist \emph{some} \(\nu\in J\) and \emph{some}
Leray--Hopf solution \(u\) on \([0,T]\) at that viscosity from \(u_0\)
such that
\begin{equation}\label{eq:assumed}
 \norm u_{\mixed{r}{s}{T}}\le M .
\end{equation}
We will show that \(\overline{\mathcal F}\) has empty interior.

\step{2. Fix the scale before taking a limit.}
Suppose instead that an open ball \(B_{\X}(v_0,R_0)\) lies in
\(\overline{\mathcal F}\). The density in Step 1 of
Lemma~\ref{lem:comparison} yields \(a_0\in C_c^\infty\cap \X\)
with \(\norm{a_0-v_0}_2<R_0/2\). Thus
\(B_{\X}(a_0,\eps)\subset\overline{\mathcal F}\) for \(\eps=R_0/2\).
By Appendix~\ref{sec:local}, there is \(0<S\le T\) so that, for
each \(\nu\in J\), a smooth solution \(a^\nu\) from \(a_0\)
exists on \([0,S]\). Here we only need a lower bound for the
lifespan uniform on \(J\), where \(\nu_->0\).

Choose \(\delta>0\) with \(\delta\sqrt E<\eps\). Let
\(\kappa=3/2-2/r-3/s>0\). Choose a single \(\lambda\ge1\)
so large that \(c/(\nu_+\lambda^2)<S\) and
\[
 b_s\delta (c/\nu_+)^{1/r}\lambda^\kappa>M .
\]
This is possible since the first expression tends to zero and
the second tends to infinity. By \eqref{eq:large} and monotonicity
under restriction,
\begin{equation}\label{eq:contradiction}
 \norm{w^{\lambda,\nu}}_{\mixed{r}{s}{S}}> M
 \quad\text{for every }\nu\in J .
\end{equation}
From now on \(\delta,\lambda,S\) are fixed. In particular any
finite smooth norm of a single \(w^{\lambda,\nu}\) on this interval
may depend on \(\lambda\).

\step{3. Approximate the separated data.}
Let \(\tau_y f(x)=f(x-y)\), and let \(y_n\in\R^3\)
satisfy \(|y_n|\to\infty\). Translations preserve \(\X\) and the
\(L^2\) norm. For every \(n\),
\[
 \norm{(a_0+\tau_{y_n}w_0^\lambda)-a_0}_2
 =\delta\sqrt E<\eps .
\]
Each of these data belongs to \(\overline{\mathcal F}\).
Choose \(u_{0,n}\in\mathcal F\) with
\begin{equation}\label{eq:approx}
 \norm{u_{0,n}-a_0-\tau_{y_n}w_0^\lambda}_2<1/n .
\end{equation}
Take corresponding \(\nu_n\in J\), \(u_n\) that fulfill the conditions of the definition of
\(\mathcal F\). Compactness of \(J\) gives a subsequence
\(\nu_n\to\nu_*\in J\), with the original indices retained.
Use just two smooth solutions at the limiting viscosity:
\[
 a=a^{\nu_*},\qquad w=w^{\lambda,\nu_*},\qquad b_n=a+\tau_{y_n}w .
\]
Thus \(b_n(0)=a_0+\tau_{y_n}w_0^\lambda\); this is why the
viscosity-independent datum in \eqref{eq:scale} matters.

\step{4. Estimate the residual at the actual viscosities.}
Expand \((b_n\cdot\nabla)b_n\) into four terms. The two
self-interactions combine with \(\partial_t b_n-\nu_*\Delta b_n\)
to give zero after projection, by translation invariance and
the two smooth equations. The residual at viscosity \(\nu_n\) is
\begin{equation}\label{eq:residual}
 F_n=(\nu_*-\nu_n)\Delta b_n+
 \PP\big((a\cdot\nabla)\tau_{y_n}w
                 +(\tau_{y_n}w\cdot\nabla)a\big).
\end{equation}
The first term has \(L^1(0,S;L^2)\) norm bounded by
\[
 |\nu_*-\nu_n|\int_0^S(\norm{\Delta a}_2+\norm{\Delta w}_2)\dd t
 \longrightarrow0 .
\]
For \(f,g\in L^4(\R^3)\), truncate to \(B(0,R)\), writing \(f_R,g_R\).
For \(|y|>2R\), \(f_R\,\tau_y g_R=0\) almost everywhere. Hence
\[
 \norm{f\,\tau_y g}_2
 \le \norm{f-f_R}_4\norm g_4+\norm{f_R}_4\norm{g-g_R}_4 .
\]
Let \(R\to\infty\) after taking the limit superior in \(|y|\).
This proves \(\norm{f\,\tau_y g}_2\to0\) and applies to vector
magnitudes as well. Use it at each time with \((f,g)=(|a|,|\nabla w|)\)
and \((|\nabla a|,|w|)\). The sum of the two product norms is bounded
by
\[
 \norm a_4\norm{\nabla w}_4+\norm{\nabla a}_4\norm w_4,
\]
which is bounded on \([0,S]\) by \(H^4\) continuity and Sobolev
embedding. Dominated convergence and \(L^2\) contractivity of
\(\PP\) give
\begin{equation}\label{eq:smallres}
 \int_0^S\norm{F_n(t)}_2\dd t\longrightarrow0 .
\end{equation}
Estimating the products before projection avoids any support
assumption about the pressure.

\step{5. Compare first, then take the limit.}
Translation invariance also yields
\[
 \int_0^S\norm{\nabla b_n}_\infty\dd t
 \le\int_0^S(\norm{\nabla a}_\infty+\norm{\nabla w}_\infty)\dd t
 =:C_{a,w}<\infty .
\]
The right side is independent of \(n\). Apply
Lemma~\ref{lem:comparison} to the restriction of \(u_n\) to \([0,S]\)
and \(b_n\) at viscosity \(\nu_n\). From
\eqref{eq:approx} and \eqref{eq:smallres},
\begin{equation}\label{eq:strong}
 \sup_{0\le t\le S}\norm{u_n(t)-a(t)-\tau_{y_n}w(t)}_2
 \le e^{C_{a,w}}\left(1/n+\int_0^S\norm{F_n}_2\dd t\right)
 \longrightarrow0 .
\end{equation}
There is no requirement that \(C_{a,w}\) stay bounded as
\(\lambda\to\infty\). Such a requirement would invalidate this
choice of limits.

Translate back by \(-y_n\). For any finite \(R\) and fixed \(t\),
\[
 \int_{B(0,R)}|\tau_{-y_n}a(t,x)|^2\dd x
 \le\int_{\{|x|\ge |y_n|-R\}}|a(t,x)|^2\dd x\longrightarrow0.
\]
The integrals are bounded by \(\sup_{[0,S]}\norm a_2^2\), so the
convergence also holds after time integration. Using
\eqref{eq:strong} for the difference from \(b_n\), we have
\begin{equation}\label{eq:local}
 \tau_{-y_n}u_n\longrightarrow w
 \quad\text{in }L^2((0,S)\times B(0,R))\quad\text{for every }R<\infty .
\end{equation}

By \eqref{eq:assumed} the translated sequence is bounded by \(M\)
in \(\mixed{r}{s}{S}\). This space is reflexive since \(1<r,s<\infty\),
so a subsequence converges weakly. Every compactly supported smooth
test belongs to the dual mixed space with conjugate exponents.
Thus \eqref{eq:local} identifies the weak limit as \(w\). Weak lower
semicontinuity yields
\[
 \norm{w}_{\mixed{r}{s}{S}}
 \le\liminf_n\norm{\tau_{-y_n}u_n}_{\mixed{r}{s}{S}}\le M ,
\]
contradicting \eqref{eq:contradiction}.

Alternatively, no weak compactness theorem for mixed spaces is
needed. Select a subsequence for which the squared \(L^2\) error
in \eqref{eq:local} on the ball of radius \(j\) is at most \(2^{-j}\)
at its \(j\)-th term. On each fixed integer ball the errors are
square summable almost everywhere by Tonelli, giving convergence
almost everywhere on the whole cylinder. By Fubini, for almost
every \(t\), Fatou in \(x\) bounds \(\int |w|^s\) by the lower limit
of the spatial integrals. Raise this inequality to \(r/s>0\) and
apply Fatou in time to get the same bound \(M^r\) on the \(r\)-th
power of the norm. In either argument \(\mathcal F\) is nowhere dense.

\step{6. One residual set for every parameter.}
Let \(\N=\{1,2,\ldots\}\) and put
\[
 \mathcal Q=\{(p,q)\in\mathbb Q^2: 1<p<\infty,\ 2<q<\infty,\
                              2/p+3/q<3/2\}.
\]
Define
\begin{equation}\label{eq:G}
 \mathcal G=\bigcap_{(p,q)\in\mathcal Q}\ 
 \bigcap_{k,m,\ell\in\N}
 \left(\X\setminus
 \overline{\mathcal F(p,q,1/k,m,[1/\ell,\ell])}\right).
\end{equation}
Each complement is open and dense by Steps 1--5. This is a countable
intersection in the complete space \(\X\), hence dense by Baire's
theorem. In particular we are not intersecting one
residual set for each real viscosity: every \(\mathcal F\) already
allows all viscosities in its interval.

Suppose that some \(u_0\in\mathcal G\) admits a solution at some
\(\nu>0\) on some \([0,T]\) with finite norm for a pair \(r,s\)
in \eqref{eq:claim}. Necessarily \(s>2\) and \(r>4/3\).
Take any finite rational \(q\) with \(2<q<s\), and define
\[
 \theta=\frac{1/2-1/q}{1/2-1/s}\in(0,1),\qquad
 \frac1{p_*}=\frac{\theta}{r}.
\]
Then \(1/q=(1-\theta)/2+\theta/s\). At almost every time,
\(\norm u_q\le\norm u_2^{1-\theta}\norm u_s^\theta\).
For \(s=\infty\) this follows directly from
\(\int |u|^q\le\norm u_\infty^{q-2}\norm u_2^2\).
When \(r<\infty\), taking the \(L^{p_*}\) norm in time uses
\(\theta p_*=r\); for \(r=\infty\) take the essential supremum.
In both cases
\[
 \norm u_{\mixed{p_*}{q}{T}}
 \le\norm{u_0}_2^{1-\theta}\norm u_{\mixed{r}{s}{T}}^\theta<\infty ,
 \qquad
 \frac2{p_*}+\frac3q
 =(1-\theta)\frac32+\theta\left(\frac2r+\frac3s\right)<\frac32 .
\]

Consequently \(2/(3/2-3/q)<p_*\). Choose a finite rational \(p\)
strictly between those two numbers, possible also when \(p_*=\infty\).
The lower endpoint is greater than one, and \((p,q)\in\mathcal Q\).
Choose \(k\) so large that \(1/k<T\). By H\"older's inequality in time,
\[
 \norm u_{\mixed{p}{q}{1/k}}
 \le (1/k)^{1/p-1/p_*}\norm u_{\mixed{p_*}{q}{T}}<\infty .
\]
Choose an integer \(m\) above this norm and
\(\ell\ge\max\{\nu,\nu^{-1},1\}\) an integer. The restricted solution
is a witness that \(u_0\in\mathcal F(p,q,1/k,m,[1/\ell,\ell])\),
contradicting \eqref{eq:G}. This proves all quantifiers of the theorem.
\end{proof}

\appendix
\section{Smooth local solutions and continuation}\label{sec:local}

We include the details needed in Lemma~\ref{lem:ring} and in Step 2
of the main proof. There are two separate requirements: a common
short interval for smooth data when \(\nu\) stays in \(J\), and
continuation for each fixed \(\mu>0\) under a bounded \(H^1\) norm.
For background on the heat semigroup, Fourier estimates and the
classical solution theory see \cite{BCD,RRS}. We use the Sobolev
and elementary functional analytic results in \cite{Br,Ev}.

\step{A.1. Product and heat bounds.}
Use \(\langle\xi\rangle=(1+|\xi|^2)^{1/2}\) and
\(\norm f_{H^m}=\norm{\langle\xi\rangle^m\widehat f}_2\)
with the unitary Fourier transform. For integers \(m\ge2\),
\begin{equation}\label{eq:tame}
 \norm{fg}_{H^m}\le C_m\big(\norm f_{H^m}\norm g_{H^2}
                              +\norm f_{H^2}\norm g_{H^m}\big).
\end{equation}
Indeed,
\(\langle\xi\rangle^m\le C_m(\langle\xi-\eta\rangle^m+
\langle\eta\rangle^m)\). Insert this in the convolution for
\(\widehat{fg}\), then use Young's \(L^2*L^1\) inequality and
\[
 \norm{\widehat f}_1\le
 \left(\int_{\R^3}\langle\xi\rangle^{-4}\dd\xi\right)^{1/2}
 \norm f_{H^2}.
\]
The integral converges in dimension three. One can first argue for
Schwartz fields and pass by density. The componentwise version holds
for tensor products. In particular \(H^m\) is an algebra. The same
Fourier argument with one derivative proves
\(\norm{\nabla f}_\infty\le C\norm f_{H^4}\).

For \(\sigma>0\), Plancherel, \(\norm{\PP(\xi)}\le1\) and
\(\sup_{\rho\ge0}\rho e^{-\nu\sigma\rho^2}\le C(\nu\sigma)^{-1/2}\)
give
\begin{equation}\label{eq:semigroup}
 \norm{e^{\nu\sigma\Delta}\PP\Div F}_{H^m}
 \le C(\nu\sigma)^{-1/2}\norm F_{H^m}.
\end{equation}
The heat operator alone is a contraction in each \(H^m\) and strongly
continuous at zero by dominated convergence in Fourier space.

\step{A.2. A common time and the continuation alternative.}
Given \(v_0\in H^m\cap \X\), solve on
\(Y_S=C([0,S];H^m\cap \X)\), with the supremum norm, the equation
\begin{align}
 v(t)&=e^{\nu t\Delta}v_0-\mathcal B(v,v)(t),\notag\\
 \mathcal B(v,w)(t)&=\int_0^t
 e^{\nu(t-\tau)\Delta}\PP\Div(v\otimes w)(\tau)\dd\tau .
 \label{eq:mild}
\end{align}
The projection makes the output solenoidal. Estimates
\eqref{eq:tame}--\eqref{eq:semigroup} and
\(\int_0^t(t-\tau)^{-1/2}\dd\tau=2\sqrt t\) imply
\[
 \norm{\mathcal B(v,w)}_{Y_S}\le C_m\sqrt{S/\nu}\,
                         \norm v_{Y_S}\norm w_{Y_S}.
\]
Time continuity follows by first removing the part with
\(0<t-\tau<\epsilon\), bounded by a constant times \(\sqrt\epsilon\),
and then using strong continuity and dominated convergence on the
remaining interval.

Write \(A=\norm{v_0}_{H^m}>0\) (zero data give the zero solution)
and choose \(S\) with \(4C_m A\sqrt{S/\nu}\le1/2\).
On the closed ball of radius \(2A\) the right side of
\eqref{eq:mild} has norm at most
\(A+4C_m A^2\sqrt{S/\nu}\le 3A/2\). The difference of two quadratic
terms is \(\mathcal B(v-w,v)+\mathcal B(w,v-w)\), giving Lipschitz
constant at most \(4C_m A\sqrt{S/\nu}\le1/2\). Banach's fixed point
theorem gives a solution. Two continuous solutions on a common
compact time interval are bounded there, so the same difference
estimate on successively short subintervals, restarting the integral
formula at their left endpoints, proves uniqueness in \(Y_S\)
without a ball restriction.

For \(\nu\in J\) we may use \(\nu_-\) in the smallness condition.
For fixed \(\nu>0\), if a maximal \(H^m\) solution had finite lifespan
but bounded \(H^m\) norm, this same condition would give a positive
restart time independent of the starting point. Restarting sufficiently
near the end and using uniqueness would extend it, a contradiction.

\step{A.3. Regularity of smooth data.}
The mild equation implies
\(\partial_t v=\nu\Delta v-\PP\Div(v\otimes v)\) in distributions,
for example by pairing its Fourier formula with a smooth test and
using the scalar heat equation for each frequency. The right side
is continuous into \(H^{m-2}\) by \eqref{eq:tame}. Integrating this
continuous derivative in \(H^{m-2}\) gives
\(v\in C^1([0,S];H^{m-2})\). The complementary projection gives a
pressure gradient \(\nabla p=-(I-\PP)\Div(v\otimes v)\).
Conversely, integration of the Fourier equation with the heat
integrating factor gives \eqref{eq:mild} for a smooth solution.

We recall the classical facts that smooth data remain smooth on the \(H^4\) lifespan and a bounded \(H^1\) norm suffices to continue them. For
\(m\ge4\), let \(P_N\) denote the sharp frequency projection to
\(|\xi|\le N\). For any solution continuous in \(H^m\), take the
\(H^m\) inner product of the truncated equation with \(P_N v\).
This is legitimate since at bounded frequencies the derivative
is continuous even into \(H^m\). Commutation with derivatives,
self-adjointness, and \(\PP P_Nv=P_Nv\) give
\begin{align*}
 \tfrac12\frac{\dd}{\dd t}\norm{P_Nv}_{H^m}^2
       +\nu\norm{\nabla P_Nv}_{H^m}^2
 &=\ip{P_N(v\otimes v)}{\nabla P_Nv}_{H^m}\\
 &\le \tfrac\nu2\norm{\nabla P_Nv}_{H^m}^2
      +\frac{C_m}{\nu}\norm v_{H^2}^2\norm v_{H^m}^2 .
\end{align*}
The last step uses \eqref{eq:tame} and Young's scalar inequality.
Integrate in time, drop the remaining dissipation and send \(N\to\infty\)
by Plancherel. The integral form of Gronwall's inequality gives
\begin{equation}\label{eq:persistence}
 \norm{v(t)}_{H^m}^2\le\norm{v_0}_{H^m}^2
 \exp\left(\frac{C_m}{\nu}\int_0^t\norm{v(\tau)}_{H^2}^2\dd\tau\right).
\end{equation}
For data in all \(H^m\), the \(H^m\) and \(H^4\) solutions coincide
on their common lifespan by uniqueness. On every compact subinterval
of the \(H^4\) lifespan the \(H^2\) norm is bounded, so
\eqref{eq:persistence} and the restart argument preclude an earlier
endpoint of any \(H^m\) solution. Thus all spatial derivatives exist
there, and differentiating the equation successively gives smoothness
in time as well.

\step{A.4. Bounded enstrophy prevents breakdown at fixed viscosity.}
Suppose for contradiction that the maximal \(H^4\) lifespan ends at
\(T_*<\infty\) and \(\sup_{t<T_*}\norm{v(t)}_{H^1}\le B<\infty\).
At each time before \(T_*\) test the equation against \(-\Delta v\).
There is no pressure term. With \(a=\norm{\nabla v}_2\),
\(d=\norm{\Delta v}_2\), we have
\begin{align*}
 \tfrac12\frac{\dd}{\dd t}a^2+\nu d^2
 &\le \norm v_6\norm{\nabla v}_3d\\
 &\le C a\cdot a^{1/2}\norm{\nabla v}_6^{1/2}d
 \le C a^{3/2}d^{3/2}
 \le \tfrac\nu2 d^2+C\nu^{-3}a^6 .
\end{align*}
Here \(\norm v_6\le C a\),
\(\norm{\nabla v}_6\le C\norm{\nabla^2v}_2=C d\)
by Sobolev and Plancherel, and the last Young inequality has
conjugate exponents \(4/3\) and \(4\). Integrating up to \(t<T_*\)
gives
\[
 \nu\int_0^t d^2\dd\tau\le a(0)^2+C\nu^{-3}B^6 T_* .
\]
Since \(\norm v_{H^2}^2=\norm v_2^2+2a^2+d^2\), this bounds
\(\int_0^{T_*}\norm v_{H^2}^2\dd\tau\).
Equation \eqref{eq:persistence} with \(m=4\) now bounds the \(H^4\)
norm up to \(T_*\), contradicting A.2. These continuation estimates
may deteriorate as \(\nu\downarrow0\); their only use in
Lemma~\ref{lem:ring} is to ensure smooth existence for each positive
viscosity. The constants in \eqref{eq:constb} were obtained independently.

\section*{Disclosure of AI use}
The proof of Theorem \ref{thm:main} and a vast majority of the writing were generated by ChatGPT Astra 6.3.

\end{document}